\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=1.08in]{geometry}
\usepackage{tikz,caption,fancyhdr,titlesec}
\definecolor{ink}{HTML}{203849}
\definecolor{lake}{HTML}{17666C}
\definecolor{rust}{HTML}{9B472B}
\definecolor{grid}{HTML}{BCC8C8}
\titleformat{\section}{\Large\bfseries\raggedright\color{ink}}{\thesection}{.65em}{}
\usepackage[hidelinks]{hyperref}

\newcommand{\byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={Boundary windows and small-loss reliability of fixed bosonic codes},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1 \pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\loss}{\mathcal L}\newcommand{\code}{\mathcal V}\newcommand{\rec}{\mathcal R}
\newcommand{\eps}{\epsilon_*}\newcommand{\phib}{\overline\Phi}
\newcommand{\ket}[1]{\lvert #1\rangle}\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
{\noindent\color{lake}\rule{2.2em}{1.5pt}\par}
\vspace{7pt}
{\noindent\LARGE\bfseries\raggedright\color{ink} Boundary windows and small-loss reliability\\of fixed bosonic codes\par}
\vspace{7pt}
{\noindent\byline\quad\small EQP.ai research laboratory\par}
\vspace{10pt}
\begin{abstract}
How accurately can a fixed finite-energy qubit in one oscillator be recovered after weak pure loss? We give upper and lower bounds on the optimal logical diamond error for factorized combs with smooth syndrome windows. A modular decoder bounds the error by a Gaussian boundary-escape probability. A measurement on the lost mode bounds it below using the overlap of the same window with its translate. Writing \(T\) for inverse loss probability, we construct fixed Schwartz encoders for which the negative logarithm of the optimal error has order \(T^\nu\) for any \(0<\nu<1\), \((\log T)^r\) for any \(r>1\), or \(T/(\log T)^\beta\) for any \(\beta>0\). Each touching-window code detects all polynomial errors but fails to detect some displacements arbitrarily close to zero. All three laws and the positive-gap order \(T\) are possible below seven mean photons with every stretched-exponential photon moment infinite. For fixed finite-dimensional Schwartz codes, superpolynomial suppression is equivalent to all-polynomial error detection. For any fixed finite-dimensional isometric code, inverse-loss-exponential suppression is equivalent to detecting a displacement ball about zero. We do not classify the intermediate rates of general codes.
\end{abstract}

\section{Two codes that pass every polynomial test}
Imagine two normalized qubit encoders on the same oscillator. On each code, every polynomial error has scalar logical compression. The scalar can differ between codes, but both pass every polynomial error-detection test. Yet the negative logarithms of their optimal errors can grow like the cube root and the square root, respectively, of inverse loss. The rate distinction lies in how the off-diagonal displacement matrix element leaves zero. All its derivatives at the origin vanish for both codes.

Here is the mechanism in this example. Encode one logical state on each of two complementary half-circles in a modular angular variable. Let the wavefunction approach their common boundary as \(\exp(-a/u^k)\), where \(u\) is distance to that boundary. A Gaussian shift crosses the boundary most economically at a depth determined by balancing \(u^{-k}\) against \(u^2/\gamma\), where \(\gamma\) is the loss probability. For \(k=1,2\) the balances give \(\gamma^{-1/3},\gamma^{-1/2}\). This explains an \emph{achievable} error. To obtain the same power for the optimum, one must show that the discarded light carries distinguishing information on that scale. Its characteristic function probes the overlap of the two boundary layers. The Gaussian cost and the overlap cost balance at the same power even though the constants need not agree.

\paragraph{Setting.}
Write \(q=x\), \(p=-i\partial_x\), \([q,p]=i\), and \(N=(q^2+p^2-1)/2\) on \(L^2(\R)\). The channel \(\loss_\eta\) mixes the oscillator with vacuum at a beam splitter of transmissivity \(\eta\) and traces out the other output. For a fixed isometry \(V:\C^d\to L^2(\R)\), \(2\le d<\infty\), set \(\code(\rho)=V\rho V^\dagger\) and
\begin{equation}\label{eq:error}
 \eps(\gamma)=\inf_{\rec}\norm{\rec\loss_{1-\gamma}\code-\id_d}_\diamond,
 \qquad 0<\gamma<1 .
\end{equation}
The infimum ranges over normal quantum channels from the oscillator to the logical system and may choose a different recovery at each \(\gamma\). We use full diamond distance, with no factor of one half. Its input is finite dimensional and may be entangled with a reference. A Schwartz encoder has range in the Schwartz space. It obeys \emph{all polynomial Knill--Laflamme (KL) identities} if, for all noncommutative polynomials \(P,Q\),
\begin{equation}\label{eq:kl}
 V^\dagger P(q,p)^\dagger Q(q,p)V=c_{P,Q} I_d .
\end{equation}
A \emph{Weyl gap} means the compression \(V^\dagger W(a,b)V\) is scalar on a ball of positive radius centered at the origin, with \(W(a,b)=e^{ibq}e^{-iap}\). Replacing \(W\) by the symmetrically ordered displacement \(D(a,b)=e^{i(bq-ap)}\) only changes a phase.

\begin{theorem}[Reliability at a touching boundary]\label{th:main}
Write \(T=1/\gamma\). For each choice of one of the following functions \(H\) there exists a single Schwartz qubit encoder satisfying \eqref{eq:kl}, having zero Weyl gap, and obeying \(-\log\eps(\gamma)=\Theta(H(T))\) as \(\gamma\downarrow0\):
\[
 H(T)=T^\nu\quad(0<\nu<1),\qquad
 H(T)=(\log T)^r\quad(r>1),\qquad
 H(T)=T/(\log T)^\beta\quad(\beta>0).
\]
There are also positive-gap examples with \(H(T)=T\). In every case the mean photon number of each normalized codeword can be below seven and simultaneously \(\langle e^{cN^\alpha}\rangle\) can be infinite on every nonzero codeword for every \(c,\alpha>0\). Constants and thresholds are allowed to depend on the encoder.
\end{theorem}

Sections~\ref{sec:cells}--\ref{sec:actions} prove the matching rates by an explicit decoder and an environmental converse. Section~\ref{sec:thresholds} explains why the two threshold tests agree with correctability to all orders and with correction of a ball, respectively. Section~\ref{sec:energy} proves the energy and moment statements. Section~\ref{sec:controls} discusses finite preparation and checks that do not require optimizing a decoder.

\paragraph{Relation to earlier work.}
Compact finite-energy syndrome windows, including smooth bumps reaching a cell boundary, occur in Matsuura, Menicucci and Yamasaki \cite[Supplementary Note~2C, Eqs.~168--181]{mmy}. Modular subsystem encodings and partial-trace decoding precede this application \cite{pbm,sdg}. In particular the boundary conditions in \cite[Eqs.~(18a)--(18b)]{sdg} relate wraparound to a logical Pauli. Amplifying after loss to obtain additive displacement noise is standard \cite[Eqs.~(79)--(82)]{albert}. Their ideal GKP fidelity bound (Eq.~13) does not establish an optimal diamond-error law for a fixed normalizable encoder. Prescribed finite-degree correction \cite{michael} and graded error algebras \cite{klv} provide the perturbative context. Our question is the error of a \emph{single} fixed code, including its best recovery, when all perturbative tests vanish. An earlier, unpublished analysis in this research program used moment indeterminacy and endpoint asymptotics for phase dephasing. That comparison is methodological: number-polynomial tests for dephasing do not establish reliability under pure loss, which probes the full position--momentum algebra. Existing quantitative GKP analyses treat loss and amplification directly \cite{zheng}; displacement-weight geometry also has general MacWilliams identities \cite{burchards}. Optimizing a confinement parameter in a dissipatively driven memory \cite{sellem} is yet another operating regime. We do not propose a new modular architecture or infer universal rate laws from the models below.

\section{A factorized comb and its displacement matrix}\label{sec:cells}
Fix \(0<w<L\). Let \(f\in C^\infty(\R)\) be real, even, normalized and supported in \([-w/2,w/2]\). Let \(h\in C^\infty(\T)\) be real, even and normalized in Lebesgue measure on the circle of length \(2\pi\), with support in \(I=[-\pi/2,\pi/2]\). In the touching case \(h>0\) throughout the interior of \(I\). The smooth extension by zero is flat at both endpoints. Set
\begin{equation}\label{eq:comb}
 a_n=\frac1{\sqrt{2\pi}}\int_\T h(\theta)e^{-in\theta}\,d\theta,\qquad
 \psi_j(x)=\sum_{n\in\Z}a_n(-1)^{jn} f(x-nL),\quad j=0,1.
\end{equation}
The coefficient sequence decreases faster than any power. On each position cell any derivative of \(\psi_j\) has at most one nonzero summand. This proves Schwartz regularity also across cell boundaries. Define the real even periodic autocorrelation
\[
 S(t)=\sum_n |a_n|^2e^{int}=\int_\T h(\theta)h(\theta+t)\,d\theta .
\]
Disjoint position cells and Parseval give \(\norm{\psi_j}=1\). Their mutual inner product is \(S(\pi)=0\): the two angular supports meet at most on a set of measure zero. Thus \(V\ket j=\psi_j\) is an isometry.

\begin{prop}\label{pr:weyl}
For \(\abs a<L-w\) the exact matrix elements are
\begin{equation}\label{eq:compress}
 \bra{\psi_j}W(a,b)\ket{\psi_\ell}
 = F(a,b)\,S\big((\ell-j)\pi+bL\big),\qquad
 F(a,b)=\int_\R f(x)f(x-a)e^{ibx}\,dx .
\end{equation}
The code satisfies \eqref{eq:kl}. If \(h\) touches both boundaries as above, no Weyl gap exists. If \(\operatorname{supp}h\) lies strictly inside \(I\), the gap is positive.
\end{prop}
\begin{proof}
A shifted cell can intersect only its unshifted copy in this range of \(a\). Translation back by \(nL\) leaves the common integral \(F\) and the coefficient \(\abs{a_n}^2e^{in((\ell-j)\pi+bL)}\). Every derivative of \(S\) at \(\pi\) is zero because one factor or the other, including its derivatives, vanishes almost everywhere in the differentiated integral. The two diagonal entries of \eqref{eq:compress} coincide. Differentiating at zero is valid on Schwartz vectors, so every \(q^ip^j\) has scalar compression. Reorder any \(P^\dagger Q\) using the canonical commutation relation to obtain \eqref{eq:kl}. For a touching window (Fig.~\ref{fig:support}) \(S(\pi-\delta)>0\) for each small \(\delta>0\), since the overlap is an interval with positive integrand. Also \(F(0,-\delta/L)\to1\). For an interior window the two angular supports stay disjoint throughout a whole neighborhood of \(\pi\).
\end{proof}

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize\sffamily,inner sep=1.2pt]
\path[use as bounding box] (0,0) rectangle (409,116);
\node[anchor=west,font=\small\sffamily\bfseries,text=ink] at (0,108) {Two logical branches on an unwrapped circle};
\draw[color=grid] (1,95)--(402,95);
\node[anchor=east] at (75,76) {Touching};
\node[anchor=east] at (75,42) {Shifted};
\draw[fill=lake!21,draw=lake] (88,69) rectangle (242,83);
\draw[fill=rust!16,draw=rust] (242,69) rectangle (396,83);
\node at (164,76) {branch 0};
\node at (319,76) {branch 1};
\draw[fill=lake!21,draw=lake] (88,36) rectangle (242,48);
\draw[fill=rust!16,draw=rust] (218,42) rectangle (372,54);
\draw[fill=ink!55,draw=ink] (218,42) rectangle (242,48);
\draw[dashed,ink!65] (242,35)--(242,83);
\draw[<->,ink] (218,29)--(242,29);
\node[anchor=north] at (229,27) {$\delta$};
\draw[ink!50] (88,12)--(396,12);
\foreach \x/\sym in {88/{-\pi/2},242/{\pi/2},396/{3\pi/2}}{
  \draw[ink!50] (\x,10)--(\x,14);
  \node[anchor=north] at (\x,9) {$\sym$};}
\end{tikzpicture}
\caption{Why flat derivatives do not imply a displacement gap. The upper strips are the two semicircular supports before translation. Moving branch 1 left by $\delta>0$ creates an overlap of length $\delta$ (dark band). For a positive touching window the product integrates to $S(\pi-\delta)>0$, even though every derivative of $S$ at $\pi$ vanishes. With support strictly inside each semicircle, a sufficiently small shift leaves the supports disjoint. The strips show supports, not wavefunction amplitudes.}\label{fig:support}
\end{figure}

\section{Upper and lower bounds from the angular boundary}\label{sec:bounds}
Write \(m=(L-w)/2\), \(g(u)=h(\pi/2-u)\) for \(0<u<\pi\), and let \(\phib(x)=\Pr(Z>x)\) for \(Z\) standard normal. We first give finite-loss bounds. The two expressions arise from different channels and are not equalities for the optimum.
\begin{theorem}\label{th:finite}
With \(v=\gamma/(1-\gamma)\), the comb \eqref{eq:comb} satisfies
\begin{align}
 \eps(\gamma)&\le 4\phib(m/\sqrt v)+4\int_0^\pi g(u)^2\phib\big(u/(L\sqrt v)\big)\,du, \label{eq:decoder}\\
 \eps(\gamma)&\ge \frac{1}{16}
 \left[\int_0^\delta g(u)g(\delta-u)\,du\right]^2
 \exp\!\left(-\frac{\delta^2}{2L^2v}\right)\label{eq:converse}
\end{align}
for every \(0<\delta\le\pi/2\) in \eqref{eq:converse}. This range follows from the position support bound and is independent of \(\gamma\).
\end{theorem}

\paragraph{Decoder.}
Take \(J=[-L/2,L/2)\). On each position residue \(y\in J\), Fourier transform the cell label and then fold the circle,
\[
 (Z\psi)(y,\theta)=(2\pi)^{-1/2}\sum_{n\in\Z}\psi(nL+y)e^{in\theta},
 \qquad \theta=s+\ell\pi\bmod 2\pi,\quad s\in I,\quad \ell=0,1 .
\]
Endpoint choices have no effect in \(L^2\). Parseval and the partition of the circle identify the oscillator unitarily with \(\C^2\otimes L^2(J\times I)\). Call the unitary \(U\). Equation~\eqref{eq:comb} gives \(Z\psi_j=f(y)h(\theta+j\pi)\) and \(U\psi_j=\ket j\otimes f h\). Our decoder \(\mathcal D\) applies \(U\) and traces out \(y,s\). In particular it does \emph{not} measure the logical half-circle label.

If \(\abs a<m\), the shifted \(f\) stays in its original cell. For an encoded input, the displaced two-component syndrome matrix at \((y,s)\) has entries
\[
 K_{\ell j}(y,s)= e^{iby} f(y-a)h(s+(\ell+j)\pi+bL).
\]
Only one of \(h(s+bL),h(s+\pi+bL)\) can be nonzero, except on a null set. Thus every \(K\) is a scalar times the identity or the logical bit flip \(X\). Let \(q_h(t)\) be the probability that an initial angle with density \(h^2\) lands in the opposite half-circle after a shift \(t\). Evenness makes the sign convention immaterial. Integration over the syndrome gives, exactly for every \(b\),
\begin{equation}\label{eq:bit}
 \mathcal D\,\Ad_{W(a,b)}\code=(1-q_h(bL))\id_2+q_h(bL)\Ad_X,\qquad \abs a<m.
\end{equation}
For \(0\le t\le\pi\), \(q_h(t)=\int_{\pi/2-t}^{\pi/2}h(s)^2ds\), extended evenly and \(2\pi\)-periodically. Since \(X\ket0\) is orthogonal to \(\ket0\), the diamond distance in \eqref{eq:bit} from the identity is exactly \(2q_h(bL)\).

Append a quantum-limited amplifier of gain \((1-\gamma)^{-1}\) to the received oscillator. The resulting displacement has independent quadratures \(A,B\sim\mathcal N(0,v)\). For instance, loss multiplies the symmetrically ordered characteristic function by a vacuum Gaussian and contracts its argument by \(\sqrt{1-\gamma}\). The amplifier reverses this contraction and multiplies by its own vacuum Gaussian. Their product is \(e^{-v|z|^2/2}\). Convexity and the bound two for the bad position events now give
\[
 \eps\le 2\Pr(\abs A\ge m)+2\,\mathbb E\,q_h(LB).
\]
Crossing to the opposite half-circle requires leaving the original interval at one of its two endpoints on the unwrapped line. Counting all exits includes even wraparounds, hence is an upper bound. The conditional Gaussian tail at depth \(u\) from one endpoint is \(\phib(u/(L\sqrt v))\). Integrate over the initial angle and use symmetry between the two endpoints to obtain \eqref{eq:decoder}. This argument does not use derivatives of \(f\).

\paragraph{Converse for arbitrary recovery.}
For any logical difference of density operators encoded as \(A\), let \(\chi_A(z)=\Tr[A D(z)]\). The complementary mode has transmissivity \(\gamma\), up to a phase-space reflection, and
\begin{equation}\label{eq:env}
 |\chi_{\loss_\gamma(A)}(z)|=|\chi_A(\sqrt{\gamma}z)|e^{-(1-\gamma)|z|^2/4}
\end{equation}
after fixing its phase convention. Continuity of Stinespring dilations \cite{ksw,ksw2} yields
\begin{equation}\label{eq:id}
 |\chi_{\loss_\gamma(A)}(z)|\le\norm{\loss_\gamma(A)}_1\le4\sqrt{\eps(\gamma)} .
\end{equation}
Indeed, compose a near-optimal recovery dilation with the channel dilation. Its complementary output is within \(2\sqrt{\epsilon}\) in channel norm of a constant output when the recovered channel is within \(\epsilon\) of identity. Trace out the recovery environment and compare the two states. Taking the infimum gives \eqref{eq:id}; the left bound uses that \(D(z)\) is unitary.

Choose as \(A\) the difference of encoded \(\ket+\) and \(\ket-\) projectors. At input argument \((0,-\delta/L)\), Eq.~\eqref{eq:compress} gives \(2 F(0,-\delta/L) S(\pi-\delta)\). Since \(f^2\) is even and normalized, \(F(0,-\delta/L)\) is its cosine average. For \(0<\delta\le\pi/2\), \(|\delta x/L|\le\delta w/(2L)<\pi/4\) on the support, so this average exceeds \(1/2\). The angular supports overlap in one interval, and evenness gives \(S(\pi-\delta)=\int_0^\delta g(u)g(\delta-u)\,du\). Use this input argument divided by \(\sqrt{\gamma}\) as the environmental test in \eqref{eq:env}. Squaring \eqref{eq:id} proves \eqref{eq:converse}.

\section{Three reliability scales}\label{sec:actions}
Set \(T=\gamma^{-1}\). Suppose \(\abs{-\log g(u)-\phi(u)}\) stays bounded on \(0<u<u_0\), where \(u_0>0\) is fixed and \(\phi\) is one of
\begin{equation}\label{eq:profiles}
 au^{-k},\quad a[\log(C/u)]^r,\quad a e^{u^{-r}} .
\end{equation}
Here \(a>0\), \(k>0\), the middle case requires \(r>1,C>\pi\), and the last allows \(r>0\). Such normalized even \(h\) exist: multiply \(e^{-\phi(u)}\) by its reflection \(e^{-\phi(\pi-u)}\) on \((0,\pi)\) and normalize. Every fixed derivative tends to zero at the endpoints. For the middle case this follows because \(e^{-a[\log(C/u)]^r}\) beats each inverse power of \(u\) in the differentiated expression. The stronger decay in the last case beats both inverse powers and finite powers of \(e^{u^{-r}}\).

\begin{lemma}[Boundary actions]\label{le:actions}
Put
\[
 R_\lambda(T)=\inf_{0<u<u_0}\left\{2\phi(u)+\lambda\frac{Tu^2}{2L^2}\right\},\qquad \lambda=1,2 .
\]
For each profile in \eqref{eq:profiles} the optimal error obeys
\begin{equation}\label{eq:actionbounds}
 (1-o(1))R_1(T)\le -\log\eps(1/T)\le (2+o(1))R_2(T).
\end{equation}
\end{lemma}
\begin{proof}
The reciprocal variance is actually \(T-1\), which changes either action by a relative \(o(1)\): replace the quadratic term by \((1-1/T)\) times itself and compare the infima. The endpoint and quadratic terms are nonnegative near zero. On a sufficiently short endpoint interval the actions have unique minimizers \(u_\lambda\) for large \(T\), by convexity. The evaluations below show \(u_\lambda\to0\), \(R_\lambda/\log T\to\infty\), and \(R_\lambda/T\to0\).

For the decoder use \(\phib(x)\le e^{-x^2/2}\) at \(x\ge0\). The integral restricted to \(u<u_0\) is at most a constant times \(e^{-R_1(T-1)}\). The remaining compact angular region and the position tail cost \(O(e^{-cT})\). Conversely the escape integral itself has exponent \((1+o(1))R_1\). To see that a neighborhood of the saddle suffices, integrate over an interval of length \(T^{-K}\) around \(u_1\). There the exponent varies by \(O(1)\) for a sufficiently large fixed \(K\), as justified below. The lower Gaussian Mills bound \(\phib(x)\ge c(1+x)^{-1}e^{-x^2/2}\) costs only \(O(\log T)\) in the logarithm.

For the environment choose \(\delta=2u_2\). Restrict the overlap integral in \eqref{eq:converse} to \(\abs{u-u_2}<T^{-K}\). The two \(\phi\) terms cost at most \(2\phi(u_2)+O(1)\), and integration costs \(O(\log T)\). Squaring the overlap and adding the Gaussian cost gives \(4\phi(u_2)+2(T-1)u_2^2/L^2+O(\log T)\le 2 R_2(T)+O(\log T)\).

For completeness, the polynomial-width interval works without differentiating the bounded perturbation in \(-\log g\). For the power and log-power cases the saddle formulas below give \(u_\lambda^{-1}\le T^b\) for some fixed \(b\); on \([u_\lambda/2,3u_\lambda/2]\) the derivative of \(\phi\) is polynomially bounded in \(T\). For the last case \(u_\lambda^{-r}\sim\log T\). Even at \(u_\lambda/2\), \(e^{u^{-r}}\le T^{O(1)}\), and all remaining factors in \(\phi'\) are powers of \(u^{-1}\). The quadratic derivative is \(O(T)\). Choose \(K\) larger than all these exponents and than \(b\). This proves the stated \(O(1)\) variation and \eqref{eq:actionbounds}.
\end{proof}

\paragraph{Power-flat endpoints.}
For \(\phi(u)=au^{-k}\) the derivative balance gives \(u_1=(2akL^2/T)^{1/(k+2)}\). Put \(\nu=k/(k+2)\). Since the quadratic term equals \(k\phi(u_1)\),
\[
 R_1(T)=C_D T^\nu,\qquad C_D=\frac{k+2}{2}(2a)^{2/(k+2)}(kL^2)^{-\nu},
 \qquad R_2(T)=2^\nu R_1(T).
\]
Consequently the lower and upper limiting values of \((-\log\eps)/T^\nu\) lie between \(C_D\) and \(2^{1+\nu}C_D\). Figure~\ref{fig:balance} shows the balance for \(k=2\). Every \(\nu\in(0,1)\) occurs. A familiar instance is \(h(\theta)\propto\exp\{-[1-(2\theta/\pi)^2]^{-k}\}\) on \(I\). Its endpoint has \(-\log g(u)\sim a u^{-k}\) with \(a=(\pi/4)^k\). Its difference from \(au^{-k}\) need not be bounded when \(k>1\). Sandwich the endpoint exponent between \((a\pm\eta)u^{-k}\) for fixed small \(\eta>0\), apply the preceding integral bounds, and let \(\eta\downarrow0\). The same bracket holds. The overlap alone has
\[
 -\log S(\pi-\delta)\sim 2^{k+1}a\,\delta^{-k}.
\]
Indeed \(u^{-k}+(\delta-u)^{-k}\) is minimized at \(\delta/2\). With \(u/\delta\) restricted to a small interval about \(1/2\), the reverse bound approaches the same coefficient as the interval shrinks. This overlap by itself would only prove a converse.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\footnotesize\sffamily]
\begin{scope}[x=90pt,y=46pt]
\foreach \y in {0,1,2,3}{\draw[color=grid,thin] (.4,\y)--(2.4,\y);\node[anchor=east] at (.4,\y) {$\y$};}
\foreach \x in {0.5,1,1.5,2}{\draw[ink] (\x,0)--++(0,-.055);
\node[anchor=north,inner sep=2pt] at (\x,-.02) {$\x$};}
\draw[ink,thin] (.4,3.1)--(.4,0)--(2.43,0);
\draw[ink!55,densely dotted] (1,0)--(1,2.96);
\begin{scope}\clip (.4,0) rectangle (2.42,3.1);
\draw[lake,line width=1.1pt,dashed] plot[domain=.42:2.4,samples=90] (\x,{.5/(\x*\x)});
\draw[rust,line width=1.1pt,dash dot] plot[domain=.42:2.4,samples=90] (\x,{.5*\x*\x});
\draw[ink,line width=1.45pt] plot[domain=.42:2.4,samples=110] (\x,{.5/(\x*\x)+.5*\x*\x});
\end{scope}
\node[rotate=90] at (.12,1.5) {normalized action};
\fill[ink] (1,1) circle[radius=2pt];
\node[anchor=north] at (1.42,-.38) {relative depth $x=u/u_1$};
\end{scope}
\begin{scope}[x=1pt,y=1pt,shift={(237pt,0)}]
\node[anchor=west,font=\small\bfseries\sffamily] at (0,128) {Contributions};
\draw[ink,line width=1.45pt] (0,110)--(20,110);
\node[anchor=west] at (24,110) {sum};
\draw[lake,line width=1.1pt,dashed] (0,91)--(20,91);
\node[anchor=west] at (24,91) {window: $1/(2x^2)$};
\draw[rust,line width=1.1pt,dash dot] (0,72)--(20,72);
\node[anchor=west] at (24,72) {noise: $x^2/2$};
\draw[grid] (0,58)--(132,58);
\node[anchor=north west,text width=128pt,align=left] at (-2,53) {Near the boundary, window mass is small. From deeper inside, escape needs a larger noise kick.};
\end{scope}
\end{tikzpicture}
\caption{Where the power-law decoder action is smallest. For $k=2$ the two terms in $R_1$ agree at its minimizing depth $u_1=(4aL^2/T)^{1/4}$. Dividing their sum by $R_1(T)$ and writing $x=u/u_1$ removes the constants. The solid curve is the sum, not the logarithm of a measured error. The environmental converse uses a different action and need not give the same constant.}\label{fig:balance}
\end{figure}

\paragraph{Log-power endpoints.}
For \(\phi=a[\log(C/u)]^r\), the saddle satisfies
\[
 u_\lambda^2=\frac{2arL^2}{\lambda T}[\log(C/u_\lambda)]^{r-1}.
\]
Writing \(y=\log(C/u_\lambda)\) gives \(2y+(r-1)\log y=\log T+O(1)\), so \(y=\tfrac12\log T+O(\log\log T)\). The quadratic term is lower order, and \(R_1\sim R_2\sim 2^{1-r}a(\log T)^r\). For \(H=(\log T)^r\),
\[
 2^{1-r}a\le\liminf\frac{-\log\eps}{H}\le\limsup\frac{-\log\eps}{H}\le 2^{2-r}a.
\]
The error beats every loss power but not a fixed stretched exponential in \(T\). At \(r=1\) this endpoint no longer vanishes to infinite order.

\paragraph{Doubly exponential endpoints.}
For \(\phi=ae^{u^{-r}}\) put \(y=u_\lambda^{-r}\). The saddle equation reads
\[
 y+(1+2/r)\log y=\log T+\log(\lambda/(2arL^2)).
\]
Thus \(y\sim\log T\). The ratio of the endpoint term \(2\phi\) to the quadratic term in the action equals \(2/(ry)\). For \(\beta=2/r\) and \(H=T/(\log T)^\beta\), \(R_\lambda\sim\lambda H/(2L^2)\). Hence
\[
 \frac1{2L^2}\le\liminf\frac{-\log\eps}{H}\le\limsup\frac{-\log\eps}{H}\le\frac2{L^2}.
\]
This order beats every \(T^\nu\), \(0<\nu<1\), yet is strictly smaller than \(T\). The coefficient \(a\) need not control a leading comparison constant to have a large effect on the onset. None of the brackets asserts that the normalized optimal logarithm converges.

\section{Two thresholds for fixed encoders}\label{sec:thresholds}
The inequalities above exploit factorization. Two limiting classes have intrinsic tests that do not require this factorization. We include the arguments to make clear where smoothness is necessary and where it is not.

\begin{theorem}\label{th:thresholds}
For a fixed Schwartz encoder with \(2\le d<\infty\), \(\eps(\gamma)=O(\gamma^M)\) for every \(M>0\) if and only if \eqref{eq:kl} holds. For any fixed isometric encoder of that dimension, even without smoothness, \(\eps(\gamma)=O(e^{-c/\gamma})\) for some \(c>0\) if and only if there is a positive Weyl gap. No such nontrivial fixed encoder has error smaller than every inverse-loss exponential.
\end{theorem}

\paragraph{A recovery common to the whole polynomial space.}
Under \eqref{eq:kl}, give the formal polynomials the Gram form \(\langle P,Q\rangle=c_{P,Q}\), quotient its null space, and complete to a Hilbert space \(H_s\). The map \(e_j\otimes[P]\mapsto PVe_j\) is isometric onto the closed span of the polynomial-error images. Invert this isometry there, trace out \(H_s\), and send the orthogonal complement to a fixed density operator after projecting onto the two subspaces. This normal CPTP channel is a correction statement on the code, not a noise model built out of unbounded polynomials.

Let \(a_0,b_0\) be the system and environment annihilation operators, \(G=a_0 b_0^\dagger-a_0^\dagger b_0\), and \(\sin^2\vartheta=\gamma\), \(\vartheta\in(0,\pi/2)\). The beam-splitter dilation applies \(e^{\vartheta G}\) to the code and vacuum. For an integer \(j\ge1\), truncate the exponential after degree \(j-1\). Each environmental component of this finite sum is a system polynomial times \(V\). Under the preceding isometry the truncated dilation factors as the unchanged logical input times a fixed, not necessarily normalized, joint syndrome/environment vector. This holds also in the presence of a reference. By the integral Taylor remainder, the operator norm difference from the true dilation on the code is at most
\begin{equation}\label{eq:taylor}
 r_j=\frac{\vartheta^j}{j!}
 \sqrt{(2j-1)!!\ \sup_{\psi\in\operatorname{ran} V,\ \|\psi\|=1}\langle \psi,N^j\psi\rangle}.
\end{equation}
To see the moment bound, first work in a sector \(\ket{n,0}\) of fixed total photon number. It is the symmetric tensor power of \(n\) identical one-photon states. A mode rotation diagonalizes \(iG\) in that sector as a sum of \(n\) one-photon signs, each equiprobable in the input state. In the \(2j\)-th moment only index tuples in which every index occurs evenly survive. Each such tuple admits a pairing of its equal indices, and there are at most \((2j-1)!!\,n^j\) pairings with assigned indices. Different total numbers remain orthogonal under \(G^j\). Summing over \(n\) proves \eqref{eq:taylor}, using the spectral theorem or the finite-sector bound followed by a domain limit. All moments exist uniformly on this fixed finite-dimensional Schwartz code.

When \(r_j<1\), the truncated dilation's norm lies within \(r_j\) of one. Normalizing its common syndrome gives an isometry within \(2r_j\) of the true dilation. The induced channels differ by at most \(4r_j\) in diamond norm, also after recovery. Thus the polynomial recovery gives \(O(\gamma^{j/2})\) for each fixed \(j\). No convergence of the infinite Taylor series is needed.

For the converse, if \eqref{eq:kl} fails, some ordered polynomial has nonscalar compression. Differentiating \(V^\dagger W(a,b)V\) at zero recovers the ordered monomials, so some finite jet has nonscalar part. Some difference of logical pure states pairs nontrivially with this part, by polarization. The scalar phase passing to \(D\) does not destroy the first nonzero homogeneous term of the resulting difference. Choose a real direction \(z\) where its homogeneous polynomial is nonzero. For the encoded difference \(A\) one has \(\chi_A(tz)=ct^j+o(t^j)\) for some \(j\ge1\), \(c\ne0\). Use fixed environmental \(z\) in \eqref{eq:env}--\eqref{eq:id} to obtain \(\eps(\gamma)\ge c'\gamma^j\). The use of a finite jet here is exactly why the first equivalence assumes regularity.

\paragraph{Weyl gap.}
If the detection ball has radius \(d_0>0\), all displacements in the open ball of radius \(d_0/2\) satisfy pairwise KL, since \(D(z)^\dagger D(z')\) is a phase times \(D(z'-z)\). The same Gram-space argument with finite linear combinations of displacements gives one normal recovery for all of them. The two-dimensional Gaussian radial tail after amplification is \(\exp[-d_0^2/(8v)]\). Twice that probability bounds the logical distance. Conversely \(\eps\le C e^{-c/\gamma}\) requires, by \eqref{eq:env}--\eqref{eq:id}, for every logical difference and fixed \(w_0\in\R^2\),
\[
 |\chi_A(w_0)|\le 4\sqrt C\exp\!\left\{\frac{(1-\gamma)|w_0|^2-2c}{4\gamma}\right\}.
\]
For \(|w_0|^2<2c\) this forces \(\chi_A(w_0)=0\), which for every difference is precisely scalar compression. Finally any nonzero logical difference has nonzero characteristic function somewhere by injectivity of the Weyl transform. Equations~\eqref{eq:env}--\eqref{eq:id} at environmental argument \(z=w_0/\sqrt{\gamma}\), with \(\chi_A(w_0)\ne0\), gives a lower bound \(c_A e^{-C_A/\gamma}\) on the error. This proves Theorem~\ref{th:thresholds}, including order \(T\) for a positive gap. It does not classify the intermediate rates of arbitrary encoders.

\paragraph{A moment-based alternative for the power family.}
Suppose in addition to \eqref{eq:kl} that \(\sup_{\psi}\langle e^{cN^\alpha}\rangle\le M\) on the unit code sphere, with \(0<\alpha<1\). Maximizing \(x^j e^{-cx^\alpha}\) bounds the moment in \eqref{eq:taylor} by \(M(j/(c\alpha e))^{j/\alpha}\). Using \(j!\ge(j/e)^j\) and \((2j-1)!!\le (2j)^j\) gives \(r_j\le C[C'\vartheta j^{(1-\alpha)/(2\alpha)}]^j\). Taking \(j\) an integer near a sufficiently small fixed multiple of \(\vartheta^{-2\alpha/(1-\alpha)}\) proves the error bound \(C e^{-c'\gamma^{-\alpha/(1-\alpha)}}\) with the same recovery, independent of \(\gamma\).

For the compact power bumps used in both coordinates (cf.\ \cite[Supplementary Eq.~181]{mmy}), the derivative bound needed here is \(C A^t(t!)^s\), \(s=1+1/k\). One can obtain it by a Cauchy estimate on a disk of radius proportional to the boundary distance \(u\) on which the real part of the bump exponent is bounded below by \(c u^{-k}\), then maximizing \(t!u^{-t}e^{-cu^{-k}}\). Integration by parts and optimization give \(|a_n|\le C e^{-c|n|^{1/s}}\). Since the cells are disjoint, this decay and the bound on \(f^{(t)}\) yield \(\|q^l p^t\psi_j\|\le C A^{l+t}(l!t!)^s\). Indeed summing \((1+|n|)^{2l}|a_n|^2\) costs at most \(C A^{2l}(l!)^{2s}\). An arbitrary word of length \(b\) in \(q,p\) can be reordered by contracting disjoint pairs with scalar commutators. Terms with \(i\) contractions have total multiplicity at most \(b!/[2^i i!(b-2i)!]\). Multiplying by the ordered-word bound \(C A^{b-2i}((b-2i)!)^s\) and summing gives \(C B^b(b!)^s\), since \(s>1\). Expanding \(N^l\) now bounds \(\langle N^l\rangle\le C B^{2l}((2l)!)^s\le C D^l(l!)^{2s}\). Markov's inequality optimized at \(l\asymp x^{1/(2s)}\), with a sufficiently small proportionality constant, gives \(\Pr(N>x)\le C e^{-c x^{1/(2s)}}\). The corresponding exponential moment exists for a smaller \(c\), uniformly on the two-dimensional code. This is also consistent with known Hermite expansion characterizations \cite{hermite}. With \(\alpha=1/(2s)\) the Taylor bound yields \(\alpha/(1-\alpha)=k/(k+2)\). The decoder in Theorem~\ref{th:finite} continues to work when no such \(\alpha\) exists.

\section{Photon tails and a common mean-energy bound}\label{sec:energy}
The preceding Taylor estimate makes a stretched-exponential photon moment sufficient for a rate. Two different obstructions show why it is not the definition of protection.

\begin{prop}[Hardy threshold]\label{pr:hardy}
On a fixed one-mode code of dimension \(d\ge2\) contained in the common polynomial domain and satisfying \eqref{eq:kl}, every nonzero vector has \(\langle e^{c\sqrt N}\rangle=\infty\) for each \(c>0\). For every prescribed \(0<\alpha<1/2\), there exist positive-gap Schwartz codes with a finite \(\langle e^{cN^\alpha}\rangle\) for some \(c>0\) uniformly over their unit sphere.
\end{prop}
\begin{proof}
Taking \(N^j\) in the KL conditions shows that the photon-number probabilities have the same moments on all logical pure states. If the Hardy moment existed for even one, the Stieltjes determinacy criterion \cite{hardy} would imply that every state had that same photon-number distribution, say \((p_n)\). Polarization yields \(V^\dagger\ket n\bra n V=p_n I_d\) for each \(n\). For \(p_n>0\) the right side has rank \(d\) while the left has rank at most one. Some \(p_n>0\) is necessary by normalization. For the other assertion take smooth compact power bumps in both coordinates with finite Gevrey order \(s=1+1/k\) chosen so \(1/(2s)\ge\alpha\), and restrict the angular bump to an interval strictly inside \(I\). Rescaling the bump does not change its order. The photon bound at the end of Section~\ref{sec:thresholds} applies, and Proposition~\ref{pr:weyl} gives a gap.
\end{proof}
In particular, no fixed finite-Fock code can belong to the superpolynomial class. More generally, a fixed Schwartz code containing even one finite-stellar-rank pure state cannot be superpolynomial: that state has an exponential photon tail, contradicting the Hardy obstruction. Indeed, a finite excitation followed by a fixed Gaussian unitary has Bargmann amplitude a polynomial times an exponential of a linear and a quadratic term with quadratic coefficient strictly below the normalizability threshold. A sufficiently small positive photon-number exponential weight merely rescales its argument and preserves normalizability.

\begin{prop}[Removal of all stretched-exponential moments]\label{pr:heavy}
In every case of Theorem~\ref{th:main}, including the positive-gap endpoint, the position bump can be chosen so that \(\langle e^{cN^\alpha}\rangle=\infty\) on each nonzero codeword for every \(c,\alpha>0\).
\end{prop}
\begin{proof}
Choose a positive even smooth bump, supported on the closed position interval, with
\[
 -\log f(w/2-u)=[\log(C/u)]^2+O(1)\quad (u\downarrow0),\qquad C>w.
\]
The product of two reflected endpoint windows provides one such function. It is flat but is not Gevrey of any finite order there. Indeed a flat function with bounds \(\norm{f^{(j)}}_\infty\le M A^j(j!)^s\) must satisfy \(\abs{f(w/2-u)}\le M(Au)^j(j!)^{s-1}\) by Taylor's remainder. For \(s\le1\), letting \(j\) tend to infinity gives zero at small \(u\). For \(s>1\), choose \(j\) near a sufficiently small multiple of \(u^{-1/(s-1)}\) to obtain an upper bound \(M'e^{-c' u^{-1/(s-1)}}\). Neither is consistent with the required positive endpoint.

Suppose a codeword \(\psi=\sum_n c_n\ket n\) had finite \(M=\sum_n |c_n|^2 e^{c n^\alpha}\). For a word of length \(j\) in creation and annihilation operators, each number vector is sent to a fixed-shift number vector with coefficient at most \((n+j)^{j/2}\), or to zero. Outputs from distinct inputs are orthogonal for that word. Expanding \(p^j\), using the triangle inequality, gives
\[
 \|p^j\psi\|\le 2^{j/2}\left(\sum_n(n+j)^j|c_n|^2\right)^{1/2}.
\]
Use \((n+j)^j\le 2^j(n^j+j^j)\) and \(\sup_{x\ge0}x^je^{-cx^\alpha}=(j/(c\alpha e))^{j/\alpha}\). The result is \(\|p^j\psi\|\le B A^j(j!)^{s}\) with \(s=\max\{1/(2\alpha),1/2\}\). The one-dimensional \(H^1\)-to-supremum estimate, applied to \(\partial_x^j\psi\), gives the same finite order in sup norm with changed constants (absorb \((j+1)^s\) into \(A^j\)). Every nonzero comb superposition has at least one occupied position cell. Its restriction there is a nonzero multiple of \(f\), which contradicts the endpoint bound. The decoder requires only the support margin in position and the converse requires only continuity of \(F(0,b)\) at zero. All three reliability scales, or the gap in the interior case, are unchanged at the level asserted.
\end{proof}

\paragraph{Uniform mean energy, nonuniform onset.}
Parseval gives \(\sum n^2|a_n|^2=\norm{h'}_2^2\). Disjoint cells and evenness then give the common mean photon number
\begin{equation}\label{eq:energy}
 \bar n=\tfrac12\left(L^2\|h'\|_2^2+\int x^2 f(x)^2\,dx+\|f'\|_2^2-1\right).
\end{equation}
It is the same for all logical states by \eqref{eq:kl}. One may change both endpoints while keeping this quantity close to its value for two Dirichlet ground states. For a window of width \(W\) start on \([0,W]\) with \(b(u)=\sin(\pi u/W)\). Let \(\chi\) be smooth, taking values in \([0,1]\), zero on \((-\infty,1]\) and one on \([2,\infty)\). With \(d(u)=\min(u,W-u)\) replace \(b\) by \(b_\delta=b\chi(d(u)/\delta)\) and extend by zero. The corner in \(d\) is harmless since \(\chi=1\) there. The difference is supported on intervals of total length \(4\delta\); it is \(O(\delta)\) in value and \(O(1)\) in derivative by the linear vanishing of \(b\). Hence \(b_\delta\to b\) in \(H^1\).

Take a positive symmetric flat function \(h_0\) with the desired endpoint profile. The normalized \(b_\delta+\lambda h_0\) agrees near the endpoints with a nonzero multiple of \(h_0\). Choose \(\delta\) small and then \(\lambda>0\) small to approximate the normalized sine in \(H^1\). Do this once for the heavy-tailed position window of width one and separately for each angular profile of width \(\pi\). Set \(L=2\). Centering each interval turns its sine into a cosine. For these normalized cosines, \(\|h'\|_2^2=1,\ \|f'\|_2^2=\pi^2\), and direct integration gives \(\int x^2 f^2=1/12-1/(2\pi^2)\). The limiting energy is
\[
 \bar n_0=\tfrac12\left(4+\tfrac1{12}-\tfrac1{2\pi^2}+\pi^2-1\right)=6.45113857\ldots .
\]
Continuity of \eqref{eq:energy} on these bounded intervals gives \(\bar n<7\). For a positive gap first slightly shorten the angular interval, whose cosine energy tends to the same limit as its width increases to \(\pi\). This completes Theorem~\ref{th:main}. The graft may have exceedingly small width and amplitude. One common energy budget does not imply common constants, preparation precision, or loss probability at which the asymptotics become visible.

For the power family with a finite photon moment there is an alternative common-energy construction. On each interval multiply its positive Dirichlet cosine by \(e^{-\xi[1-(2x/W)^2]^{-k}}\), where \(x\) is measured from the midpoint. For fixed \(k\) and \(\xi>0\) this has the same Gevrey order and same endpoint power, with a rescaled coefficient. As \(\xi\downarrow0\) it tends to the cosine in \(H^1\): the extra term from differentiating the exponential is uniformly bounded near each endpoint by \(C\xi u^{-k}e^{-c\xi u^{-k}}\) because the cosine vanishes linearly. It vanishes pointwise off the boundary, so dominated convergence applies. Normalization preserves the limit. This gives the same seven-photon budget for an example with the Gevrey tail certificate as for the non-Gevrey examples. The general graft argument does not assume this multiplicative construction works for a doubly exponential profile.

\section{Truncation, thermal noise and quantitative checks}\label{sec:controls}
\paragraph{Finite Fock approximation.}
Let \(\Pi_D=\sum_{n=0}^D\ket n\bra n\), and put \(\tau_D=\norm{V^\dagger(I-\Pi_D)V}<1\). Define \(V_D=\Pi_DV(V^\dagger\Pi_DV)^{-1/2}\). Then
\begin{equation}\label{eq:cutoff}
 |\epsilon_{*,V_D}-\epsilon_{*,V}|\le 4\sqrt{\tau_D}
\end{equation}
for every common channel, including at every \(\gamma\). Indeed the omitted part of \(V\) has norm \(\sqrt{\tau_D}\). The singular values of \(\Pi_D V\) lie in \([\sqrt{1-\tau_D},1]\) and its polar isometry is \(V_D\), so the polar correction adds at most \(1-\sqrt{1-\tau_D}\le\sqrt{\tau_D}\). Isometric channel distance is at most twice isometry distance; compose with any common recovery and take both infima. For the standard two-Gevrey-window power family, \(\tau_D\le M e^{-cD^\alpha}\) with \(\alpha=\nu/(1+\nu)\). For any fixed \(A>0\), a sufficiently large code-dependent multiple of \(\gamma^{-(1+\nu)}\) for \(D\) makes \eqref{eq:cutoff} at most \(e^{-A\gamma^{-\nu}}\) at small \(\gamma\). This is a sufficient approximation certificate, not a converse on cutoff cost or a fixed noise-independent error floor. It does not supply a stretched-exponential tail bound for the heavy-tailed variants.

\paragraph{Fixed finite thermal occupation.}
For an attenuator of the same transmissivity and fixed environment mean occupation \(n_{\rm th}<\infty\), the post-amplification quadrature variance is \(v(1+n_{\rm th})\). This follows from the thermal characteristic-function factor \(e^{-(1-\eta)(2n_{\rm th}+1)|z|^2/4}\) in place of the vacuum factor. In particular, thermal attenuation itself is pure loss followed by an independent Gaussian displacement of variance \(\gamma n_{\rm th}\). Any thermal recovery can thus be used after pure loss by appending this extra noise. Its optimal error can be no smaller than the pure-loss optimum. The decoder's upper bound uses the larger variance, which changes each of the three rates only by constant factors or lower-order logarithms. Thus the orders, not necessarily the constant brackets, persist for fixed \(n_{\rm th}\). No growing-temperature claim follows.

\paragraph{Numerical controls.}
The following finite checks probe particular steps of the proof. None measures the optimal fidelity. For \(h(\theta)\propto\exp[-(1-(2\theta/\pi)^2)^{-1}]\) on \(I\), Fourier-shift the two angular codewords on a uniform periodic grid, fold into two branches and trace out the syndrome to obtain a normalized Choi matrix. Compare it with \eqref{eq:bit} using independent quadrature for \(q_h\). For nine shifts from \(-1.1\) through \(3.5\) radians, the maximum trace-norm discrepancies at \(2^{14},2^{16},2^{18}\) points were about \(2.11\times 10^{-4},5.28\times 10^{-5},1.32\times 10^{-5}\). The fourfold decrease is consistent with first-order quadrature at the folding boundary. At \(2^{16}\) points the largest trace-preservation residual was \(7.06\times 10^{-15}\) or less. Independently, in the sector of \(n\) total photons the beam-splitter matrix couples adjacent environmental occupations \(j,j+1\) with magnitude \(\sqrt{(n-j)(j+1)}\). For \(n=1,2,3,7,13,25\) and eight moment orders per sector, comparison to the binomial sign moments used to prove \eqref{eq:taylor} gave maximum relative discrepancy below \(5.6\times 10^{-16}\).

For five normalized profiles and four loss settings each, log-domain quadrature evaluated the two-endpoint escape-probability bound (half the angular term in \eqref{eq:decoder}) and the environmental witness at \(\delta=2u\), with \(u\) the numerical escape integrand saddle in log coordinates. All twenty trial shifts have \(0<\delta<1.30<\pi/2\), within the cosine bound used above. They do not numerically optimize recovery. Restricting the quadrature to within 55 logarithmic units of its peak is not interval arithmetic. Off-optimum double-exponential overlaps in a nested optimization were too narrow for reliable double-precision integration; the trial-point calculation avoids that failure. Figure~\ref{fig:saddles} shows a separate 100-digit test that evaluates the scalar actions at five values \(\log T=20,50,100,300,1000\). At the largest, ratios to their leading scale were \(1\) for powers \(k=1,2\), \(0.9841\) for the squared logarithm, and \(1.0492,1.0179,1.0075\) for doubly exponential profiles with \(r=1,2,4\), respectively (\(a=1,L=2\), \(C=1\) in the local log-action test). Nine grafted angular windows using a single position window gave means about \(6.5340\) photons at \(\delta=10^{-3},\lambda=10^{-6}\). The all-parameter assertions rest on the integrals and bounds proved above, not extrapolation of these tests.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize\sffamily,inner sep=2pt]
\node[anchor=west,font=\small\sffamily\bfseries] at (0,140) {Local action divided by its leading scale};
\node[anchor=west] at (0,120) {Endpoint};
\node[anchor=west] at (103,120) {$\log T$:};
\draw[grid] (0,111)--(410,111);
\node at (152,120) {20};
\node at (210,120) {50};
\node at (268,120) {100};
\node at (326,120) {300};
\node at (384,120) {1000};
\node[anchor=west] at (0,101) {Power, $k=1$};
\fill[grid!26] (126,93.7) rectangle (178,108.3);
\node at (152,101) {1.0000};
\fill[grid!26] (184,93.7) rectangle (236,108.3);
\node at (210,101) {1.0000};
\fill[grid!26] (242,93.7) rectangle (294,108.3);
\node at (268,101) {1.0000};
\fill[grid!26] (300,93.7) rectangle (352,108.3);
\node at (326,101) {1.0000};
\fill[grid!26] (358,93.7) rectangle (410,108.3);
\node at (384,101) {1.0000};
\node[anchor=west] at (0,85) {Power, $k=2$};
\fill[grid!26] (126,77.7) rectangle (178,92.3);
\node at (152,85) {1.0000};
\fill[grid!26] (184,77.7) rectangle (236,92.3);
\node at (210,85) {1.0000};
\fill[grid!26] (242,77.7) rectangle (294,92.3);
\node at (268,85) {1.0000};
\fill[grid!26] (300,77.7) rectangle (352,92.3);
\node at (326,85) {1.0000};
\fill[grid!26] (358,77.7) rectangle (410,92.3);
\node at (384,85) {1.0000};
\node[anchor=west] at (0,69) {Log power, $r=2$};
\fill[lake!14] (126,61.7) rectangle (178,76.3);
\node at (152,69) {0.6535};
\fill[lake!14] (184,61.7) rectangle (236,76.3);
\node at (210,69) {0.8144};
\fill[lake!14] (242,61.7) rectangle (294,76.3);
\node at (268,69) {0.8907};
\fill[lake!14] (300,61.7) rectangle (352,76.3);
\node at (326,69) {0.9554};
\fill[lake!14] (358,61.7) rectangle (410,76.3);
\node at (384,69) {0.9841};
\node[anchor=west] at (0,53) {Double exp., $r=1$};
\fill[rust!15] (126,45.7) rectangle (178,60.3);
\node at (152,53) {4.0759};
\fill[rust!15] (184,45.7) rectangle (236,60.3);
\node at (210,53) {1.9162};
\fill[rust!15] (242,45.7) rectangle (294,60.3);
\node at (268,53) {1.4300};
\fill[rust!15] (300,45.7) rectangle (352,60.3);
\node at (326,53) {1.1479};
\fill[rust!15] (358,45.7) rectangle (410,60.3);
\node at (384,53) {1.0492};
\node[anchor=west] at (0,37) {Double exp., $r=2$};
\fill[rust!15] (126,29.7) rectangle (178,44.3);
\node at (152,37) {1.7704};
\fill[rust!15] (184,29.7) rectangle (236,44.3);
\node at (210,37) {1.2860};
\fill[rust!15] (242,29.7) rectangle (294,44.3);
\node at (268,37) {1.1458};
\fill[rust!15] (300,29.7) rectangle (352,44.3);
\node at (326,37) {1.0529};
\fill[rust!15] (358,29.7) rectangle (410,44.3);
\node at (384,37) {1.0179};
\node[anchor=west] at (0,21) {Double exp., $r=4$};
\fill[rust!15] (126,13.7) rectangle (178,28.3);
\node at (152,21) {1.3032};
\fill[rust!15] (184,13.7) rectangle (236,28.3);
\node at (210,21) {1.1183};
\fill[rust!15] (242,13.7) rectangle (294,28.3);
\node at (268,21) {1.0612};
\fill[rust!15] (300,13.7) rectangle (352,28.3);
\node at (326,21) {1.0223};
\fill[rust!15] (358,13.7) rectangle (410,28.3);
\node at (384,21) {1.0075};
\end{tikzpicture}
\caption{How quickly the endpoint actions reach their limiting scale. Entries are the 100-digit saddle calculation for $R_1$ divided by its leading expression, rounded to four decimals ($a=1$, $L=2$, local log-power model $C=1$). Teal marks ratios below one and rust above. Gray marks the two power rows, identically one by the monomial formula. Even at $\log T=1000$ the $r=1$ doubly exponential profile is almost five percent above its leading expression. These are scalar-action checks, not channel-error simulations.}\label{fig:saddles}
\end{figure}

\paragraph{Limitations.}
The two finite-loss estimates involve different operations. The decoder amplifies and discards syndrome information; the converse tests one environmental observable and loses constants in dilation continuity. They do not determine a sharp error constant. Infinite precision in smooth compact supports and an ideal partial trace are mathematical assumptions, not a finite-circuit compiler. Finally, the energy comparison fixes a mean and does not equate photon distributions. Irregular endpoints and nonfactorized geometries are outside the three-family calculation.

\clearpage
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. Generative AI assisted with the mathematical research. The model used in the original research has not been established. Astra 6.2 assisted with the preparation of this manuscript. Some parts of this contribution, but not all, have been checked and understood by a human. The results are presented with written proofs. No comprehensive human proof verification or formalization is claimed.

\end{document}